\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\pos}{\succeq 0}
\title{Strict sign alternation for Kimberling's\\ reciprocal floor series on $[1,2)$}
\author{Christopher D. Long}
\date{December 3, 2026}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Strict sign alternation for Kimberling's reciprocal floor series on [1,2)}}
\begin{document}
\maketitle
\begin{abstract}
We determine all real $r\in[1,2)$ for which the reciprocal of
$\sum_{n\ge0}\lfloor(n+1)r\rfloor x^n$ has strictly alternating coefficients.
The parameters form two families of half-open intervals accumulating at $2$
and $4/3$. Tan proved alternation and convergence of successive coefficient
ratios on the first interval of the upper family. We prove both conclusions on
every interval and exhibit a finite obstruction at every excluded parameter.
Counting the jumps of a floor sequence twice reduces the lower family to a
recurrence with sparse signed forcing. Five rational polynomial divisions and
one partition into eighteen cells complete its positivity proof. We also
determine how the ratio limits approach $-1$ at both accumulation points and
give examples illustrating the dependence on the integer part above $2$.
\end{abstract}

\section{The classification}
For $r\ge1$, put
\[
 F_r(x)=\sum_{n\ge0}\fl{(n+1)r}x^n,\qquad
 F_r(x)^{-1}=\sum_{n\ge0}c_n(r)x^n,\qquad a_n(r)=(-1)^n c_n(r).
\]
Kimberling asked about the signs and successive ratios at the golden ratio
and on $[3/2,5/3)$ \cite{kim}. On this interval Tan \cite[Theorem 1]{tan}
proved strict alternation, a Fibonacci lower bound for $a_n$, and a unique
simple dominant pole for the reciprocal. Tan also certified 24 decimal places
of the golden-ratio limit, established failure at $5/3$, and gave a
counterexample to a separate proposed minimization. Our question is which other
slopes support strict alternation.

\begin{theorem}\label{thm:main}
For $1\le r<2$, $a_n(r)>0$ for every $n\ge0$ if and only if $r$ lies in
one of the following intervals, with $k\ge1$:
\begin{align}
 I_k&=\left[2-\frac1{2k},\ 2-\frac1{2k+1}\right),\label{eq:I}\\
 J_{2k-1}&=\left[\frac{8k-3}{6k-2},\ \frac{8k+1}{6k+1}\right).\label{eq:J}
\end{align}
For each such $r$, $1/F_r(x)$ has a unique pole of least modulus, at
$-\rho$ with $0<\rho<1$, and this pole is simple. There are $K>0$ and
$R>\rho$ such that
\[
 a_n(r)=K\rho^{-n}+O(R^{-n}),\qquad
 L(r):=\lim_{n\to\infty}\frac{c_{n+1}(r)}{c_n(r)}=-\rho^{-1}.
\]
\end{theorem}

Tan's interval is exactly $I_1$. The next upper intervals are
$[7/4,9/5)$ and $[11/6,13/7)$. The first two lower intervals are
$[5/4,9/7)$ and $[13/10,17/13)$. All four listed left endpoints are
included, and all four right endpoints are excluded. The theorem classifies
strict alternation even when $r$ is irrational. Classification of ratio limits
at all excluded parameters is a separate question.

\section{Jump positions and a pole criterion}
We use $A_r(z)=1/F_r(-z)$, $C(z)=(1+z)^2$, and $B_r(z)=C(z)F_r(-z)$.
Write $U\pos$ for coefficientwise nonnegativity, and use $U\preceq V$ for
$V-U\pos$. All identities below can first be read as formal series.
The jump sums converge absolutely on every compact subset of the unit disk.

If $r=M+\alpha$ with $M\ge1$ integral and $0<\alpha<1$, counting the
levels reached by $\lfloor(n+1)\alpha\rfloor$ gives
\begin{equation}\label{eq:first}
 B_r(z)=M+(1+z)\sum_{j\ge1}(-z)^{\ce{j/\alpha}-1}.
\end{equation}
Indeed, a level $j$ contributes for exactly the indices $n\ge\ce{j/\alpha}-1$.
Alternatively, write $r=M+1-1/t$ with $t>1$. The identity
$\ce{(n+1)/t}=1+\#\{j\ge1:\lfloor jt\rfloor\le n\}$ yields
\begin{equation}\label{eq:upper}
 B_r(z)=M-z-(1+z)\sum_{j\ge1}(-z)^{\fl{jt}}.
\end{equation}
Both counts include the equality cases, which determine the endpoint
convention in Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:pole}
Suppose $A=P/(1-H)$, where $P,H$ are analytic on $|z|<g$ for some
$0<g\le1$, $P\pos$, $P(0)>0$, $H\pos$, and $H(0)=0$. Suppose the support
of $H$ has greatest common divisor one and
$\lim_{x\uparrow g}H(x)>1$ (allowing infinity). Then $A$ has the
coefficient asymptotic in Theorem~\ref{thm:main}, with $H(\rho)=1$ and
$K=P(\rho)/(\rho H'(\rho))$. If every coefficient of $P$ is positive,
so is every coefficient of $A$.
\end{lemma}
\begin{proof}
$H$ increases strictly on $(0,g)$, so there is a unique $\rho\in(0,g)$ with
$H(\rho)=1$ and $H'(\rho)>0$. For $|z|<\rho$, $|H(z)|\le H(|z|)<1$.
At $z=\rho e^{i\theta}$, equality $H(z)=1$ requires $e^{in\theta}=1$
for every $n$ in the support. The gcd condition forces $z=\rho$.
Choose $R\in(\rho,g)$ with no further zero on or inside $|z|=R$,
using isolation of zeros. Subtract $K/(1-z/\rho)$ and apply Cauchy's
estimate on $|z|=R$. Finally $A=P\sum_{j\ge0}H^j\succeq P$.
\end{proof}

\section{The intervals accumulating at two}
Take $M=1$ and $r\in[3/2,2)$. In \eqref{eq:upper}, set
$t=(2-r)^{-1}=d+v$, $d=\lfloor t\rfloor\ge2$, $0\le v<1$.
If $d$ is odd, the first jump contributes $+(1+z)z^d$ to $B_r$
and the next jump starts in degree at least $2d$. Through degree $d+1$,
\[
 A_r=\frac{C}{1-z}-z^d\frac{(1+z)^3}{(1-z)^2}+O(z^{d+2}).
\]
Thus $a_{d+1}=4-5=-1$ throughout every odd cell.

Suppose $d$ is even. Separate the first jump and collect the other terms
of even and odd exponent in $z^d E$ and $z^d N$, respectively. Thus
\[
 N=\sum_{\substack{j\ge2\\ \lfloor jv\rfloor\ {\rm odd}}}
      z^{(j-1)d+\fl{jv}},\qquad E\pos,
 \qquad B_r=1-z-z^d(1+z)(1+E-N).
\]
With $G=1-z-z^d$, this is $B_r=G(1-H)$, where
\[
 H=z^d\left(S+\frac{(1+z)E}{G}\right),\qquad
 S=\frac{z-(1+z)N}{G}.
\]
If $s_n=\coef{n} S$ and $s_n=0$ for $n<0$, then $s_0=0$ and
$s_1=\cdots=s_d=1$. For $n\ge d+1$ the recurrence is
$s_n=s_{n-1}+s_{n-d}-\coef{n}(1+z)N$. The terms of $N$ have gaps
at least $d\ge2$ and its first possible term has degree $d+1$.
The subtracted coefficient is at most one, so induction gives $s_n\ge1$
for every $n\ge1$. In particular $H$ contains consecutive degrees.

Let $g$ be the positive zero of $G$, so $g^d=1-g$. For each negative
tail term the exponent is at least $(j-1)d+1$, whence
\[
 N(g)<\frac{g^{d+1}}{1-g^d}=1-g.
\]
The strict inequality holds also at $d=2$: if $v=0$ the sum is empty,
and for $v>0$ some $\lfloor jv\rfloor$ exceeds one. Since
$g\ge(\sqrt5-1)/2$ (evaluate $G$ there), $g-(1+g)N(g)>0$.
Thus $S$ and $H$ diverge as $z\uparrow g$. The series $1/G$ is nonnegative
and analytic for $|z|<g$, by its geometric expansion. Lemma~\ref{lem:pole}
with $P=C/G$ proves all assertions on the even cells $I_k$.

\section{A second jump count below three halves}
For $1\le r<5/4$, the first four floors are $1,2,3,4$, giving $a_3=0$.
For $4/3\le r<3/2$, the first three are $1,2,4$, giving $a_2=0$.
On the remaining interval $[5/4,4/3)$ write
\[
 r=1+\frac1{3+1/t}=\frac{4t+1}{3t+1},\qquad
 t=m+v,\quad m\ge1,\quad 0\le v<1,\quad q=3m+1,\quad h=q+2.
\]
A unit cell in $t$ maps increasingly onto
$J_m=[(4m+1)/(3m+1),(4m+5)/(3m+4))$.

\begin{lemma}\label{lem:second}
With $Q=C(1+z^3)$, we have $A_r=Q/D$ where
\begin{equation}\label{eq:lower}
 D=1-z^4-C\sum_{k\ge1}(-z)^{kq+2+3\fl{kv}}.
\end{equation}
\end{lemma}
\begin{proof}
Put $w=-z$ and $e_j=3j+\ce{j/t}-1$. Equation~\eqref{eq:first}
gives $B_r=1+(1-w)\sum_{j\ge1}w^{e_j}$. The difference $e_{j+1}-e_j$
is three except at $j=\lfloor kt\rfloor$, $k\ge1$, where it is four.
At such a jump $\ce{j/t}=k$. Subtracting the same sum shifted by three yields
\[
 (1-w^3)\sum_{j\ge1}w^{e_j}
 =w^3-(1-w)\sum_{k\ge1}w^{3\fl{kt}+k+2}.
\]
Now multiply $B_r$ by $1-w^3$ and substitute $\fl{kt}=km+\fl{kv}$.
\end{proof}

For even $m$, $q$ is odd. The first correction in $D$ is $+Cz^h$.
Through degree $h+1$,
\[
 A_r=\frac Q{1-z^4}-z^h\frac{QC}{(1-z^4)^2}+O(z^{h+2}).
\]
The coefficients of the first term from degree four onward repeat
$3,3,1,1$, beginning in residue class zero. The second fraction starts
$1+4z$. It follows that $a_{q+2}=0$ when $m\equiv0\pmod4$ and
$a_{q+3}=-3$ when $m\equiv2\pmod4$. These witnesses cover the whole cell.

For odd $m$, $q$ is even. Define
\[
 N=\sum_{\substack{k\ge2\\\fl{kv}\ {\rm odd}}} z^{(k-1)q+3\fl{kv}},
 \qquad E=\sum_{\substack{k\ge2\\\fl{kv}\ {\rm even}}} z^{(k-1)q+3\fl{kv}}.
\]
Then $D=1-z^4-z^h C(1+E-N)$. Starts of terms in $N$ are separated by
at least $q$. The first possible start is $q+3$. We now show that the
negative contribution can be absorbed coefficient by coefficient.

\section{Positivity on the lower family}
\subsection{The symmetric factorization for \texorpdfstring{$q\ge10$}{q at least 10}}
Put
\[
 G=1-z^4-\tfrac12z^h C,\qquad S=\frac{C(1-2N)}{G},\qquad
 H=z^h\left(\tfrac12 S+\frac{CE}{G}\right).
\]
Direct multiplication gives $D=G(1-H)$. Write $f_n=\coef{n}C(1-2N)$.
With negative subscripts read as zero, the coefficients of $S$ satisfy
\begin{equation}\label{eq:rec}
 s_n=s_{n-4}+\tfrac12s_{n-h}+s_{n-h-1}+\tfrac12s_{n-h-2}+f_n.
\end{equation}
The negative forcing consists of disjoint blocks $(-2,-4,-2)$, so $f_n\ge-4$.

\begin{lemma}\label{lem:seed}
For $q=10,16,22,\ldots$, $s_n\ge0$ for every $n$ and $s_n\ge4$ for
all sufficiently large $n$, uniformly in $v$ for fixed $q$.
\end{lemma}
\begin{proof}
First take $q\ge40$. Up to degree $q+1$ the coefficients equal those
of $C/(1-z^4)$, namely the repeated block $(1,2,1,0)$.
In degrees $q+2$ through $q+5$ the only possible negative block starts
at $q+3$. Inserting that block in \eqref{eq:rec} gives the following
lower bounds whether or not it occurs:
\[
\begin{array}{c|rrrr}
 q\bmod 4 &s_{q+2}&s_{q+3}&s_{q+4}&s_{q+5}\\ \hline
 0&3/2&0&0&2\\
 2&3/2&2&0&0
\end{array}
\]
For $q+6\le n\le2q+2$ the forcing is zero. The last three delayed
terms in \eqref{eq:rec} sample the initial four-periodic block, with
weighted sum at least one. Thus $s_n\ge s_{n-4}+1$. This gives
$s_n\ge4$ on $[q+18,2q+2]$ and $s_n\ge9$ on the last four indices
of this interval, by iteration along each residue class.

On $[2q+3,2q+21]$ only $k=3$ can give another negative block.
Along each residue class modulo four the block therefore costs at most
four in total. All other terms in the recurrence are nonnegative by
induction, so $s_n\ge9-4=5$ here. From $n=2q+22$ onward all four
delayed indices are at least $q+18$. If their values are at least four,
\eqref{eq:rec} gives $s_n\ge3\cdot4-4=8$. This closes the induction.

For the five smaller values use the coefficientwise bound
\begin{equation}\label{eq:maj}
 N\preceq U_q=\frac{z^{q+3}}{(1-z^q)(1-z^{2q+6})}.
\end{equation}
Indeed, if $\lfloor kv\rfloor=2j+1$ then $k\ge2j+2$ and its exponent
is $(q+3)+j(2q+6)+(k-2j-2)q$. As $1/G\pos$, division with
$N=U_q$ gives lower bounds $b_n$ for the true coefficients $s_n$.
Table~\ref{tab:cert} records exact minima for $B=4q+25$.
The last $q+6$ indices include all delays needed to start induction:
after degree $B$ use \eqref{eq:rec} with the \emph{actual} $f_n\ge-4$.
It follows again that every subsequent $s_n$ is at least four.
\end{proof}

\begin{table}[ht]
\centering
\caption{Finite lower bounds from $b_n=\coef{n} C(1-2U_q)/G$.
The final column is the minimum for $B-q-5\le n\le B$.}
\label{tab:cert}
\begin{tabular}{rrrr}
\toprule
$q$&$B$&$\min_{0\le n\le B} b_n$&Final window\\
\midrule
10&65&0&$959/8$\\
16&89&0&$717/4$\\
22&113&0&$251$\\
28&137&0&$288$\\
34&161&0&$739/2$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The first lower interval}
For $q=4$, the asymmetric choice
\[
 G=1-z^4-z^6(1+z),\qquad
 S=\frac{z+z^2-CN}{G},\qquad H=z^6\left(S+\frac{CE}{G}\right)
\]
again gives $D=G(1-H)$. Writing $f_n=\coef{n}(z+z^2-CN)$ now gives
$s_n=s_{n-4}+s_{n-6}+s_{n-7}+f_n$ with $f_n\ge-2$.
Through degree 25 only $k\le7$ can occur in $N$. All the floors
$\lfloor kv\rfloor$ involved are constant on the half-open cells of
$[0,1)$ cut out by fractions $j/k$, $0\le j<k\le7$. Evaluating at
their 18 distinct left endpoints yields $s_n\ge0$ through degree 25.
The column minima at degrees 19 through 25 are respectively
\[
 2,\quad 4,\quad 4,\quad 4,\quad 6,\quad 7,\quad 6.
\]
Thereafter the recurrence gives $s_n\ge3\cdot2-2=4$ by induction.
The appendix specifies both finite computations.

\subsection{Divergence at the renewal boundary}
In either factorization, write $G=1-\sum_i w_i z^i$ with $w_i>0$.
The weights sum to three. Its unique positive zero $g$ lies in $(0,1)$,
and $1/G\pos$ is analytic on $|z|<g$. In the symmetric case set $b=2$,
and in the asymmetric case set $b=1$. Eventually $u_n=s_n-b\ge1$
in both cases. The true forcing obeys $f_n\ge-2b$, so
\[
 u_n=\sum_i w_i u_{n-i}+f_n+2b\ \ge\ \sum_i w_i u_{n-i}.
\]
Take $M_0$ so large that all values $u_{M_0-i},\dots,u_{M_0}$ are
at least one for every delay $i$. Comparison with the recurrence for
$1/G$, initialized by its constant term one and zero in negative degrees,
gives $u_{M_0+j}\ge\coef{j}(1/G)$ for all $j\ge0$. Hence $S(x)\to+\infty$
as $x\uparrow g$, and $H$ diverges there as well. This comparison rules out
cancellation of the positive zero of $G$ in $S$.

The symmetric $H$ has positive coefficients at $h,h+1$, since $S$
begins $1+2z$. The asymmetric $H$ has positive coefficients at $7,8$,
since $S$ begins $z+z^2$. In both cases $P=Q/G$ has positive
coefficients in every degree: $Q$ is positive in degrees $0,1,2,3$,
and $1/G\succeq1/(1-z^4)$. Lemma~\ref{lem:pole} now applies to $A_r=P/(1-H)$.
Together with the obstructions this proves Theorem~\ref{thm:main}.

\section{How the ratio limit approaches minus one}
Let $W$ be the positive real inverse of $w\mapsto we^w$.
The approach to $-1$ has a logarithmic correction on both sides of the
classification.
\begin{theorem}\label{thm:scale}
As $r\uparrow2$ through the intervals $I_k$, put $\delta=2-r$. Then
\[
 L(r)=-1-\delta W(2/\delta)+O\bigl(\delta^2\log^2(1/\delta)\bigr).
\]
As $r\uparrow4/3$ through the intervals $J_{2k-1}$, put $\delta=4/3-r$.
Then
\[
 L(r)=-1-3\delta W\bigl(1/(3\delta)\bigr)
       +O\bigl(\delta^2\log^2(1/\delta)\bigr).
\]
Both error bounds are uniform in the position within each interval.
\end{theorem}
\begin{proof}
Write $p=d$ on the upper intervals and $p=q$ on the lower ones.
The jump sums in \eqref{eq:upper} and \eqref{eq:lower} tend uniformly to
zero on every compact subdisk as $p\to\infty$, by geometric domination.
The remaining denominators tend respectively to $1-z$ and $1-z^4$.
Their lack of a positive zero on $[0,1)$ gives $\rho\to1$ uniformly.
Also $\rho<g$, where $g^d=1-g$ in the upper case and
$g^{q+2}C(g)=2(1-g^4)$ in the symmetric lower case. These equations give
$g\to1$ and $g^p\to0$. Thus $\rho^p\to0$ uniformly.

After the first term the absolute tail of each jump sum at $\rho$ is bounded
by its first term times $\rho^p/(1-\rho^p)$, since exponent gaps are at
least $p$. The two zero equations therefore give, respectively,
\[
 1-\rho=(1+\rho)\rho^d(1+O(\rho^d)),\qquad
 1-\rho^4=C(\rho)\rho^{q+2}(1+O(\rho^q)).
\]
In each case $1-\rho=K_0\rho^p(1+O(1-\rho))$, with $K_0=2$ or $1$.
Set $y=-p\log\rho$. Since $1-\rho=(y/p)(1+O(y/p))$, we have
$ye^y=K_0p(1+O(y/p))$. This first gives $y=O(\log p)$.
Taking logarithms and using $(y+\log y)'\ge1$ then gives
$y=W(K_0p)+O(\log p/p)$.
Consequently $\rho^{-1}=1+W(K_0p)/p+O(\log^2p/p^2)$.
Finally $d=\delta^{-1}-v$ and $q=(3\delta)^{-1}-3v$ in their respective
cases. Replacing $p$ by the indicated real argument changes $W(K_0p)/p$
by $O(\log p/p^2)$, using $W'(x)=W(x)/(x(1+W(x)))$.
\end{proof}

For comparison, taking $r\uparrow4/3$ first at each fixed coefficient gives
$A_r\to Q/(1-z^4)$ by \eqref{eq:lower}. Its coefficients from degree four
repeat $3,3,1,1$, so the corresponding signed successive ratios cycle
through $-1,-1/3,-1,-3$. Theorem~\ref{thm:scale} takes the large-degree
limit first. At $r=2$ itself, $1/F_2(x)=(1-x)^2/2$.

\section{What changes above two}
For $r=M+p/b$ with integers $M\ge1$ and $0<p<b$, grouping
$j$ modulo $p$ in \eqref{eq:first} gives a polynomial denominator:
\begin{equation}\label{eq:rat}
 A_r(z)=\frac{C(z)(1-(-z)^b)}
 {M(1-(-z)^b)+(1+z)\sum_{j=1}^p(-z)^{\ce{jb/p}-1}} .
\end{equation}
Two families survive for every integer part.
\begin{proposition}
For integral $M\ge1$, strict alternation and a unique simple dominant
pole hold at $r=M+1-1/d$ for every even $d\ge2$, and at $r=M+1/4$.
They also hold throughout a sufficiently small right neighborhood of
each of these parameters. Nevertheless $a_9(13/5)=-959/1024$.
\end{proposition}
\begin{proof}
At the first family \eqref{eq:upper} gives
$A_r=C(1-z^d)/(M-z-(M+1)z^d)$. At the second, \eqref{eq:first}
gives $A_r=C(1-z^4)/(M-z^3-(M+1)z^4)$. In either expression write
the denominator as $D_0=M-z^s-(M+1)z^b$, with $(s,b)=(1,d)$
or $(3,4)$. The decomposition
\[
 \frac{1-z^b}{D_0}=\frac1M\left(1+\frac{z^s+z^b}{D_0}\right)
\]
has nonnegative coefficients. Using all multiples of $s$ in the expansion
of $1/D_0$ and all degrees from zero to two in $C$ gives strict positivity at
every index. The nonconstant terms of $1-D_0/M$ have coprime degrees.
Their sum at one exceeds one, so $D_0$ has a unique simple zero of least
modulus $\rho\in(0,1)$ by the circle argument of Lemma~\ref{lem:pole}.
The numerator is positive there. In the first family the growth factor
$\lambda=1/\rho$ satisfies $M\lambda^d-\lambda^{d-1}=M+1$.

For right stability fix one such $r_0$ and choose a radius $R\in(\rho,1)$
with $F_{r_0}(-z)$ having just the one simple zero in $|z|\le R$.
As $r\downarrow r_0$, each floor stabilizes, and the coefficients grow
at most linearly, uniformly near $r_0$. Thus $F_r(-z)$ and its derivative
converge uniformly on $|z|\le R$. Rouch\'e's theorem and reality give a
single simple real zero $\rho_r\to\rho$. Subtraction of its pole gives,
uniformly, $a_n(r)=K_r\rho_r^{-n}+O(R^{-n})$, since the remainder is
uniformly bounded on $|z|=R$ and $K_r\to K_{r_0}>0$.
This proves positivity for a common tail. The finitely many earlier
coefficients coincide with those at $r_0$ for all sufficiently close
$r\ge r_0$. Finally \eqref{eq:rat} at $13/5$ gives the stated ninth
coefficient by division. Its fractional part $3/5$ also occurs at
$8/5\in I_1$.
\end{proof}

A necessary restriction is available for every $M$. If
$r=M+\alpha$, $0\le\alpha<1/4$ gives $a_3=0$, and $1/3\le\alpha<1/2$
gives $a_3=-3/M^2$ by direct inversion through degree three.
For $1/2\le\alpha<1$ put $d=\lfloor(1-\alpha)^{-1}\rfloor$.
When $d$ is odd, \eqref{eq:upper} gives
\[
 a_{d+1}=\frac{(M+1)^2}{M^{d+2}}-\frac3{M^2}-\frac2{M^3}<0.
\]
Here $d\ge3$ and $(M+1)^2<M^2(3M+2)$ for $M\ge1$.
Thus the remaining candidates have $1/4\le\alpha<1/3$ or lie in an
even $d$ cell. A full classification for larger integer parts remains open
in this analysis.

\appendix
\section{Reproducing the finite certificates}\label{sec:certificate}
Both divisions in Section 5 use the same elementary operation. Given
the coefficients $f[0],\ldots,f[B]$ of the numerator and a denominator
$1-\sum_i w_i z^i$, compute, in increasing order,
\[
 s[n]=f[n]+\sum_{i\le n}w_i s[n-i]\qquad(0\le n\le B).
\]
For Table~\ref{tab:cert}, initialize $f$ with the coefficients of $C$.
For each $j,\ell\ge0$ with $a=q+3+j(2q+6)+\ell q\le B$, add
$(-2,-4,-2)$ at positions $a,a+1,a+2$, discarding positions above $B$.
Use the four weights from \eqref{eq:rec}. In the $q=4$ case initialize
with $z+z^2$ for each distinct reduced fraction $j/k\in[0,1)$ with
$k\le7$. For $i=2,\ldots,7$ with $\lfloor iv\rfloor$ odd, add
$(-1,-2,-1)$ at $4(i-1)+3\lfloor iv\rfloor$ and its next two positions,
truncating at 25. Divide with unit weights at $4,6,7$. All operations use
integers or dyadic rationals. The finite windows verify the base cases for
the infinite inductions, including every irrational slope in each cell.

The accompanying \href{https://github.com/octonion/reciprocal-floor-series/blob/main/verify.py}{Python verifier}
implements these instructions using the standard library. As a separate
indexing check it also inverts the original series directly for all 490
reduced slopes in $[1,2)$ of denominator at most 40, through degree 100
or the stated obstruction, whichever is larger.

\paragraph{Contribution and verification.}
Christopher D. Long proposed the floor-trick approach and directed the
investigation. OpenAI Codex assisted with developing and checking the proofs,
reproducing the exact arithmetic, and writing the manuscript. The text is
primarily AI-generated. The contributor reports having checked and understood
some of the paper.


\begin{thebibliography}{9}
\bibitem{kim} C. Kimberling, All coefficients positive, Problem 5,
\emph{Fibonacci Quarterly} \textbf{57}, no. 5 (2019), 171--172, notes on p. 175.
See also \href{https://mathoverflow.net/q/258155}{MathOverflow 258155}
and \href{https://mathoverflow.net/q/259821}{259821}.
\bibitem{tan} W. Tan, \emph{Signs and ratio limits for Kimberling's reciprocal
floor series}, \href{https://hexagonmath.org/2612.00290v1}{Hexagon 2612.00290v1} (2026).
\end{thebibliography}
\end{document}